\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[margin=1.06in,top=1.02in,bottom=1in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{microtype,needspace,fancyhdr,titlesec,xcolor}
\usepackage{accsupp}
\DeclareRobustCommand{\copyformula}[2]{\BeginAccSupp{method=hex,unicode,ActualText={#1}}\(#2\)\EndAccSupp{}}
\usepackage[unicode,bookmarksopen=false]{hyperref}
\input{glyphtounicode}
\definecolor{ink}{HTML}{173954}
\definecolor{link}{HTML}{105F68}
\definecolor{slate}{HTML}{475D70}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={A proposed proof of Greene's conjecture on alternating links and double branched covers},
pdfauthor={Joshua Wicoff},
pdfsubject={Proposed proof of the alternating link conjecture, K3 Problem 1.17},
pdfkeywords={Greene, Conway mutation, double branched covers, alternating links, 3-manifolds}}
\fancypagestyle{first}{\fancyhead{}}

\titleformat{\section}{\color{ink}\Large\bfseries}{\thesection.}{0.48em}{}
\titleformat{\subsection}{\color{ink}\large\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{13pt plus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt}{4pt}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{link}LOW-DIMENSIONAL TOPOLOGY \enspace / \enspace K3 PROBLEM 1.17}\par
\vspace{4pt}
\noindent{\fontsize{19}{23}\selectfont\bfseries\color{ink}\raggedright
A proposed proof of Greene's conjecture on\\
alternating links and double branched covers\par}
\vspace{6pt}
\noindent{\large\bfseries Joshua Wicoff}\quad
{\small\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\enspace\textperiodcentered\enspace
\href{mailto:joshuawicoff@gmail.com}{joshuawicoff@gmail.com}}\par
\noindent{\color{link}\rule{\linewidth}{0.7pt}}\par

{\small\noindent \textbf{Abstract.} We propose that the unmarked double branched cover of a tame link in \copyformula{005300B3}{S^3} determines whether the link is alternating. The question is whether a manifold that arises from an alternating link can also arise from a nonalternating one. We compare the two covering involutions. A crossing label in integral homology controls the effect of flypes on a family of based meridians. This gives a restriction on symmetries of a hyperbolic cover. We transfer the restriction to hyperbolic pieces by Dehn filling, compare the involutions on Seifert pieces, and identify the remaining gluing ambiguities with Conway mutations. An appendix treats the marked mutation of a hidden Conway sphere.\par}

\needspace{4\baselineskip}\subsection{The question and the proposed result}

A link is alternating if it admits a diagram in which overpasses and underpasses alternate along every component. Write \copyformula{03A320820028004C0029}{\Sigma _2(L)} for the double cover of \copyformula{005300B3}{S^3} branched over \(L\). Forget the projection, the ramification set and the covering involution. Can the remaining three-manifold distinguish an alternating link from a nonalternating one?

\needspace{5\baselineskip}\smallskip\noindent\begingroup\color{ink}\textbf{Proposed theorem.} Let \(A\) and \(B\) be tame links in \copyformula{005300B3}{S^3}. If \copyformula{03A32082002800410029}{\Sigma _2(A)} and \copyformula{03A32082002800420029}{\Sigma _2(B)} are homeomorphic and \(A\) is alternating, then \(B\) is alternating. For prime nonsplit links the argument gives equivalence up to Conway mutations and possible mirroring. If the common cover is closed hyperbolic, equivalence up to mirroring suffices.\par\endgroup\smallskip

The first assertion is \href{https://etnyre.math.gatech.edu/TechTopology/2011/GreeneQuestions.pdf\#page=2}{Greene's Conjecture 0.3}~\cite{Gr1}. The corresponding question in \href{https://bpb-us-e2.wpmucdn.com/websites.umass.edu/dist/b/22144/files/2026/04/K3-problem-list-watermarked.pdf\#page=26}{K3, Problem 1.17}~\cite{K3} asks for a mixed pair. Our proposed answer is no. K3 cites Conjecture 1.4 in Greene's published paper. The \href{https://arxiv.org/pdf/1103.0487\#page=4}{preprint, p. 4}~\cite{Gr2} numbers it 1.3. For two nonsplit alternating links, Greene's Theorem 1.1 gives equivalence up to mutation when the covers are orientation-preservingly homeomorphic. Forgetting orientation allows a mirror as well. The point here is to start with just one alternating branch.

\needspace{3\baselineskip}\noindent \textbf{Prior partial results.} The \href{https://github.com/AlecKriebel/Math/pull/251}{Kriebel project, problem 2676}~\cite{KP} records the prime and exterior reductions, the integral homology action, restrictions on involutions of a hyperbolic cover, and a family of examples built by splicing two trefoil exteriors. We use these as prior work. The \href{https://github.com/AlecKriebel/Math/blob/6eeedff15c241644e419e0de3a4b3e4586294498/unsolved_math_prioritization/attempts/2676/RESULT.md}{partial results} leave the general hyperbolic and toroidal cases open.

\needspace{3\baselineskip}\noindent \textbf{Plan of the proof.} Sections 2--4 use a simple graph extracted from the alternating projection to control a symmetry centralizing the alternating deck action. The key is that one conjugation works for all the selected meridians. Sections 5--6 recover this control on a hyperbolic piece while retaining its boundary markings. Sections 7--9 treat fibered pieces and assemble the comparisons. Appendix A supplies the preservation of alternation used at the seams.\par\newpage

\needspace{5\baselineskip}\section{Reduction}

An orientation reversal is absorbed by mirroring one link. Use smooth representatives of tame links and smooth manifold identifications, by three-dimensional smoothing. Denote the branched cover by \(Y\) and call its covering transformation a deck involution. Each meridian in the exterior maps to 1 in \copyformula{2124002F0032}{\mathbb{Z}/2}. The empty branch locus, if allowed, has disconnected cover and is immediate.

Lift a splitting sphere or a connected-sum sphere. The first gives a connected sum of covers with one extra \copyformula{005300B9002000D70020005300B2}{S^1 \times  S^2}, the second gives an ordinary connected sum of covers. By Smith and the equivariant sphere theorem only the unknot has cover \copyformula{005300B3}{S^3} and prime nonsplit links have irreducible covers. Conversely a nontrivial link with irreducible cover is prime nonsplit. See \href{https://arxiv.org/pdf/2510.12372\#page=9}{Boileau--Kitano--Nozaki, Lemma 3.1}~\cite{BKN}. Take prime decompositions after splitting. By Menasco's visibility of splitting and composition in reduced alternating diagrams, the factors of \(A\) can be taken alternating. Three-manifold prime uniqueness matches the nontrivial nonsplit prime factors of \(B\) to covers of such factors. None is an extra \copyformula{005300B9002000D70020005300B2}{S^1 \times  S^2}. Alternatingness survives split union and connected sum along any components, by joining cut edges so the strand types alternate. Thus assume \(A\) and \(B\) prime nonsplit and nontrivial.

\(Y\) is an irreducible rational homology sphere and \(L\)-space by \href{https://arxiv.org/pdf/math/0309170\#page=9}{Ozsváth--Szabó, \S{}3}~\cite{OS}. Neither exterior can be toroidal, by \href{https://arxiv.org/html/2106.14378v5}{Boyer--Gordon--Hu, Theorem 2.13}~\cite{BGH1}, for a prime toroidal link with irreducible exterior in an integral homology sphere at degree two. If \(Y\) is spherical the links are equivalent by \href{https://rendiconti.dmi.units.it/volumi/57/017.pdf\#page=3}{Mecchia--Schilling, Theorem 1.2}~\cite{MSch}. Otherwise neither exterior is Seifert, since \href{https://arxiv.org/html/2402.15914v1}{Boyer--Gordon--Hu, Theorem 1.1 and Proposition 2.1}~\cite{BGH2} force the underlying Seifert link to be ADE, with spherical double cover. In particular the exteriors are hyperbolic. For the remaining closed Seifert case see \S{}9, including projective bases. In \S{}\S{}3--6 take \(Y\) non-Seifert. For prime nonsplit links we prove preservation of alternatingness under Conway mutation in Appendix A. This property is recorded in \href{https://arxiv.org/pdf/1103.0487\#page=4}{Greene, p. 4}, citing Menasco.

\needspace{5\baselineskip}\section{A marked crossing in the cover}

For any double branch quotient with simply connected underlying space, the orbifold group is obtained by killing squares of meridians in the branch complement. The parity kernel is the upstairs group. Conjugates of meridians are involutions generating the orbifold group, as may be seen by bounding loops by disks transverse to the branch locus. Fix one such meridian \(m\). Products of the other generators with \(m\) generate the even group and \(m\) inverts each product. Thus the deck action on integral first homology is \copyformula{22120049}{-I}, including on torsion. This also works for branch arcs in a punctured three-sphere.

For a diagram of \(A\), quotienting the orbifold group by the commutator subgroup of its even subgroup gives the generalized dihedral group on \copyformula{00480020003D00200048208100280059002C21240029}{H = H_1(Y,\mathbb{Z})}. Label meridians by their reflection coordinates relative to \(m\). The Wirtinger relations are the Fox relations of twice the over-color equaling the sum of the two under-colors. These present \(H\) after setting one arc color to zero, since a Fox coloring in any abelian group with this normalization conversely defines a dihedral representation with the specified reflection at \(m\).

For each crossing take the over-color minus either under-color up to sign. This records the product of two adjacent local meridians up to sign. A change of common path to the crossing ball conjugates that product, giving at most negation in \(H\). In the crossing ball the orbifold group is the free product of two cyclic groups of order two. Indeed the two arcs form a trivial tangle, and the two adjacent meridians give free generators before imposing their square relations. Their product generates the even subgroup, which is infinite cyclic. A homeomorphism of crossing balls preserves meridian parity and takes this generator to itself or its inverse. Its image in \(H\) is therefore natural up to sign, even when the projection sphere is turned over. It is also transported by a flype, matching the deleted crossing to the created crossing. For all unchanged crossing balls this follows locally. For the moving one take the four ends at the boundary of the stationary tangle in \href{https://arxiv.org/pdf/2002.08191\#page=7}{Boyle, Figure 4}~\cite{Boy}, based through the upper hemisphere there. The difference at the old crossing is the difference of the two colors on one end pair. At the new one use the other end pair. Those meridians in the stationary ball are unchanged, and the alternating sum of the four colors vanishes. Indeed arc colors in a tangle disk are sums of adjacent region potentials, obtained by crossing an edge of color \(d\) via \(x \mathrel{\BeginAccSupp{method=hex,unicode,ActualText=21A6}\mapsto\EndAccSupp{}} d - x\). Going around a crossing gives precisely the Fox relation for path independence. The four boundary sums cancel alternately. This also handles a crossingless stationary tangle.

In a reduced alternating diagram choose the black Tait graph \(G\). Orient its edges arbitrarily and the dual edges by consistent quarter turns. The difference of the black potentials on a diagonal is the difference on the corresponding white diagonal up to a single global choice of sign. This follows from the overpass equation and alternatingness. For instance when the black regions are northeast and southwest and the overpass horizontal, southwest minus northeast equals southeast minus northwest. Either gives the unsigned crossing label. Conversely prescribed differences integrate to potentials on both graphs precisely when they sum to zero along cycles in each. The two additive choices of region constants disappear upon taking arc colors modulo translation. The dual integral flow lattice is the cut lattice of \(G\). Thus \(H\) is the free integral edge group modulo the sum of the cut and flow lattices, with the crossing classes represented by the unit coordinates up to sign.

Neither lattice contains a vector of squared length one because \(G\) has no loops or bridges. The lattices are orthogonal. If distinct unit coordinates have the same class up to sign, their signed difference, of squared length two, must therefore be entirely a flow or entirely a cut. Such a pair consists of parallel edges in \(G\) or its dual.

\needspace{5\baselineskip}\section{What a flype can move}

Consider the connected four-valent projection of \(A\). It is four-edge-connected. A smaller cut has size two by parity and contradicts primeness of the reduced projection. Split recursively at any four-edge cut with at least two vertices on each side, capping each side with a formal vertex. Each shore is connected by the lower cut bound. A four-edge bond gives a simple dual circuit and hence a Conway circle in the projection, without any essentiality requirement. Capping preserves the lower cut bound by expanding the cap. The operation terminates, since each child is smaller. Three-vertex terminal graphs are doubled triangles. For at least four vertices a parallel pair would give a nontrivial cut of size at most four about its endpoints. Thus a larger terminal graph is simple with at least five vertices.

If no simple terminal graph occurs the cover has no hyperbolic piece. In fact remove vertex disks from the doubled triangles. The two parallel strands on each side give the elementary tangle whose cover is a pair of pants times a circle, by reflecting the pants across the three holes and reversing the fiber circle. Real crossings plug in solid tori. The two-crossing case is a union of two rational tangles. Such torus gluings have zero simplicial volume by subadditivity along amenable boundaries, since the blocks have circle self-covers of arbitrary degree. Equivalently, fill any compressible solid-torus side first. Nonfiber fillings extend a Seifert structure and fiber fillings split the planar block into lens summands and solid tori by capping vertical annuli. The remaining splitting is into Seifert blocks.

Fix a simple terminal graph \(R\) when there is one. Expand away from this vertex of the splitting tree. This gives a partition of the original crossings into nonempty connected parts, one disk per vertex of \(R\) with four external ends, including single-crossing disks. The interpart graph is \(R\) with its planar incidence orders.

\needspace{3\baselineskip}\noindent \textbf{Cut observation.} Every cut of size four has one shore contained in one part. Otherwise both shores meet at least two parts. Round any split part to either side provided both shores meet its complement. Both rounded cuts still have size four. Indeed submodularity applied to the shore and the part bounds the union cut and the intersection cut together by eight. Each costs at least four. Apply the same argument to the opposite shore to round the other way. One can predetermine a rounding leaving at least two whole parts on each side. Choose distinct representatives from two parts met by each shore, with the four parts different. This is possible since each shore meets two and their union meets at least five. Assign split parts accordingly. At each intermediate step the two prescribed parts on each side ensure the complement condition. This gives a prohibited cut of \(R\).

Parallel Tait edges, primal or dual, correspond to crossings in a single part. Their two-edge circuit through the two regions and the crossings separates the remaining projection into two sides. Each nonempty side requires at least four edge ends at those crossings and has only four available. If a side is empty two parallel projection edges join the crossings, impossible between distinct parts. Otherwise both sides yield four-edge cuts. If both sides lie individually within parts then they and the two crossings account for at most four parts. Thus one side has its complement contained in a part, placing both crossings there.

\needspace{3\baselineskip}\noindent \textbf{The returning map.} Let \(f\) be an orientation-preserving symmetry of the alternating pair with a lift acting by \copyformula{00B10049}{\pm I} on \(H\). Use the homeomorphism form of \href{https://annals.math.princeton.edu/1993/138-1/p03}{Menasco--Thistlethwaite, Main Theorem}~\cite{MT}. Factor \(f\) up to isotopy of pairs through standard flypes and flat diagram maps, returning to the given diagram. If orientations of the links are specified, orient the target by transport. See \href{https://arxiv.org/pdf/2002.08191\#page=13}{Boyle, Theorem 4.6 and the paragraph before it} and \href{https://pi.math.cornell.edu/~bfontain/partiii.pdf\#page=15}{Fontaine's flat formulation, Definitions 2.7--2.9 and Theorem 2.10}~\cite{Fon}. A flat map has a product representative near the projection sphere. We can also accommodate turning the entire projection over, which interchanges its two sides.

Track parts as sets of crossings, with \(x\) at the removed crossing replaced by the newly created one. Call edges joining different parts external edges. Use oriented external edges with direction prescribed by their two part labels in some fixed order. They correspond bijectively to edges of \(R\).

At a standard flype let \(U\) and \(W\) be the turned and stationary tangles. At least one meets multiple parts since \(U\), \(W\) and \(x\) together account for at least five parts. Call such a tangle \(L\). The four ends of \(L\) give a four-edge cut, since \(x\) is outside \(L\) and a smaller cut is impossible. The cut observation puts the entire complementary set \(C\) of crossings in a single part \(i\). In particular this includes \(x\). Before and after the flype, each of the four ends connects a crossing in \(L\) to a crossing in the complementary disk. A strand returning without meeting a crossing in either disk would reduce the edge cut below four. The new diagram is again reduced prime alternating. This argument allows the smaller of \(U\) and \(W\) to have no crossings.

Every external edge has a segment inside \(L\), as \(C\) is in \(i\). Edges internal to the disk of \(L\) are transported rigidly. Each strand at its boundary still runs to part \(i\) on the other side, even if the specific crossing changes. Thus external edges and their directions near the \(L\) ends correspond exactly. The graph of parts remains \(R\). Each part has four outgoing edges and hence is connected, as is its complement. The same cut observation applies again because it used just this partition and \(R\).

Contract the parts in the plane, retaining the cyclic orders of the four exits of each. This is well defined. A small regular neighborhood of a connected part has all other vertices in a single complementary disk by connectedness of the complement. Fill its other faces. Equivalently contract a spanning tree of each part and erase its internal loops, which cannot separate any other vertices from one another. The cyclic orders of all parts other than \(i\) are unchanged when \(L\) is stationary and reversed when \(L\) is turned. This holds even if some of their edges end at the boundary of \(L\), by taking the neighborhoods inside \(L\).

The same sign holds at \(i\). Indeed \(R\) minus \(i\) is connected by four-edge connectivity. Keep the four short stubs to \(i\). The cyclic orders on the other vertices determine the oriented regular neighborhood of this remaining graph, including the order of the stubs on a single boundary component. The missing star lies in the complementary disk there, where its four nonintersecting radii force its cyclic order. This proves the assertion without transporting a system of spheres through the sequence.

\needspace{3\baselineskip}\noindent \textbf{Based meridians.} Use the two balls above and below the projection, detouring over and under the crossing balls, as in \href{https://arxiv.org/pdf/1906.06571\#page=2}{Hass--Thompson--Tsvietkova, \S{}2}~\cite{HTT}. For either choice of side form one tuple in the link group, indexed by the external edges. Take a small meridian on each edge with local linking sign \(+1\) for its prescribed direction. Approach all meridians from the chosen side, basing them by paths in the interior of the same ball. Regard the tuple up to one simultaneous conjugation. The ball has simply connected interior, and the meridian may slide anywhere in that open edge with its approach on the same side.

At a flype one can take all base paths in the chosen half of the large tangle ball \(L\), using the segments just proved to exist there. Indeed the open half after the crossing detours is connected, is contained in the corresponding global ball and meets every chosen segment from that side. On it the flype is the identity or the rigid half-turn in \href{https://arxiv.org/pdf/2002.08191\#page=7}{Boyle, Figure 4}. Thus it takes the entire tuple to the corresponding tuple, changing chosen side precisely when the cyclic orders reverse. Ambient orientation and the directed segments preserve the signs of the meridians. Flat maps have the same rule immediately from their product representatives. Changes of basepoint between steps give only a common conjugation.

At the return each crossing is in its original part by \S{}2 and the parallel-edge observation. Thus every part is fixed, and so is every directed external edge by simplicity of \(R\). Reversal of cyclic order is impossible with four distinct incident edges fixed. The upper tuple therefore returns to the upper tuple, up to one common conjugation. This is stronger than preservation of the individual conjugacy classes of meridians.

The upper tuple contains two noncommuting meridians. For the four edges leaving any part, the simple dual circuit passes through two different black regions \(u\) and \(v\). Two consecutive ends flanking a white region have colors differing by the black potential difference \copyformula{00750020221200200076}{u - v}. In the edge presentation map a directed edge to head minus tail in the degree-zero vertex group modulo the graph Laplacian. This kills flows and cuts and maps that potential difference to the vertex difference up to sign. If it were a Laplacian of an integral function, sum over its proper maximum set. At least two edges leave that set, each contributing at least one, whereas the vertex difference sums to at most one. Thus the two based meridians have different reflection images, using paths on the upper hemisphere continued to the common Wirtinger basepoint. Commuting parabolic meridians in a hyperbolic link group lie in a single cusp stabilizer. They would be from the same component and equal up to inversion, because a cusp stabilizer is abelian and a conjugator identifying its parabolic fixed point with itself belongs to it. This contradicts their distinct reflections.

Remove the common inner conjugation. The resulting automorphism fixes these two meridians individually. By Mostow--Prasad the automorphism is induced by conjugation by an orientation-preserving hyperbolic isometry of the universal cover. An isometry centralizing two noncommuting parabolics is trivial. It fixes their two distinct fixed points and centralizes a nonzero translation at one. Hence the exterior outer action is trivial. Passing to the orbifold group and restricting to the parity kernel gives for the lift either the trivial outer class or the deck class, according to the parity of the inner conjugator.

\needspace{5\baselineskip}\section{Closed hyperbolic covers}

Let \(a\) be the alternating deck action. Realize the finite actions separately as isometries, using \href{https://msp.org/gt/2009/13-2/gt-v13-n2-p15-s.pdf}{Dinkelbach--Leeb, Theorems H and 5.5}~\cite{DL} and Mostow--Prasad. Specifically, compose the conjugating map with the inverse of the isometry representing its marking. The resulting change induces the trivial outer class. For a compact core take invariant cusp truncations, adjusting heights along equivariant collars. This change induces the identity on each peripheral homology in the original marking. The normalizer of the rank-two cusp subgroup is the subgroup itself. Thus we may use the same finite isometry group without assuming a joint finite action in advance.

For closed hyperbolic \(Y\), any orientation-preserving isometry centralizing \(a\) and acting trivially on \(H\) belongs to \(\{1,a\}\). It descends to the alternating pair, which has a simple terminal graph by \S{}3, and \S{}3 identifies its outer class. Isometries inject into the outer group. Let \(b\) be the other branch isometry and \(r = ab\). By \S{}2 the product acts trivially on \(H\). If \(r\) has even order its half-power is a nonidentity involution centralizing \(a\), hence equals \(a\). But then \(a\) commutes with \(b\), \(r\) has order two, and \(b\) is the identity, impossible. For odd order \(m\), conjugation of \(a\) by \(r\) to the power \copyformula{0028006D221200310029002F0032}{(m-1)/2} gives \(b\) since \(a\) inverts \(r\). This proves the claim in the closed hyperbolic case.

\needspace{5\baselineskip}\section{Incompressible tori and markings}

For toroidal non-Seifert \(Y\) take equivariant JSJ systems separately by \href{https://doi.org/10.1007/BF01389073}{Meeks--Scott}~\cite{MS} and match them by isotopy, using uniqueness. The torus bundle exception has positive first Betti number. Each torus separates because \(Y\) is a rational homology sphere. The graph is a tree. If an incompressible torus is disjoint from its deck translate, the image torus in the exterior is incompressible since a compressing disk lifts. It cannot be peripheral since its lifts would compress after putting back the ramification cores. This contradicts \S{}1. A side-exchanging invariant torus gives the same contradiction by pushing slightly off in an equivariant collar. An invariant torus with sides preserved and free action would give an embedded torus in the exterior and the same compression argument. Thus every JSJ torus is preserved on both sides with the elliptic action, four fixed points and matrix \copyformula{22120049}{-I}. Here an involution fixing the torus pointwise is excluded by orientation and local linearization.

The images of the tori are therefore spheres marked at four points, and quotient pieces are three-spheres minus open balls. Each deck restriction acts by \copyformula{22120049}{-I} on integral first homology of its piece by \S{}2. These statements hold for either branch action, with all vertex and boundary labels fixed. In the remainder, peripheral matrices compare maps between the already identified copies of a torus, not matrices between independently chosen slope bases.

\needspace{5\baselineskip}\section{Hyperbolic pieces}

Let \(P\) be any hyperbolic JSJ component and \(a\) the isometry marking the restriction from \(A\). We prove that any orientation-preserving isometry \(c\) centralizing \(a\), acting trivially on \copyformula{0048208100280050002C21240029}{H_1(P,\mathbb{Z})} and preserving each cusp with peripheral matrix \(I\), lies in \(\{1,a\}\). For a cusped piece the second possibility is excluded on the boundary. Induct on the maximum number of disjoint nonparallel incompressible tori in \(Y\), finite by Haken finiteness. The closed hyperbolic case is \S{}4.

When \(P\) has cusps, a JSJ torus projects by \S{}5 to an essential Conway sphere. A compression separating two ends from two lifts to a compression of the torus. A peripheral loop cannot compress by mod-two intersection. Boundary parallelism is impossible for this meridional four-punctured sphere on torus boundaries, and an incompressible boundary-compressible surface there would be a disk or a boundary-parallel annulus.

By \href{https://arxiv.org/pdf/1906.06571\#page=5}{Hass--Thompson--Tsvietkova, Proposition 3.2} the reduced alternating projection has a visible prime tangle decomposition unless it is a standard pseudo-Montesinos diagram. In their \href{https://arxiv.org/pdf/1906.06571\#page=4}{Figure 2}, the two connectors of boxes 1 and 3 run above those of 2 and 4 at both crossings, up to viewing direction. Put the two layers at different heights and separate by a sphere meeting the four cyclic edges. Each side is two rational tangles joined by parallel strands up to boundary parametrization. The cover is therefore built of elementary blocks and solid tori, impossible with \(P\) present. Take a visible prime decomposition. Its lift \(T\) is incompressible by the Conway-sphere lifting criterion, see \href{https://arxiv.org/pdf/1910.13131}{Champanerkar--Kofman--Purcell, \S{}3}~\cite{CKP}. We do not assume this \(T\) is a JSJ torus.

Keep the side \(X\) of \(T\) containing \(P\). Indeed any incompressible torus can be put parallel to a JSJ torus or within a Seifert piece. To check the marking, take equivariant splittings on both cut sides and add \(T\). Suppressing product collars and merging matching Seifert blocks preserves all hyperbolic regions. Thus the hyperbolic subgroup is the canonical one up to conjugacy. Its normalizer is itself by the splitting tree, since a nonabelian vertex group fixes no incident edge with abelian stabilizer. The restricted outer class is independent of the inner adjustment used to preserve that subgroup. This identifies the old \(a\) on \(P\) with the restriction on the cut side.

Replace the opposite tangle with an alternating rational tangle of matching boundary type. The over and under types at the four ends alternate cyclically by the checkerboard convention. Positive continued fractions \([n,n]\), with a fixed rotation or mirror as needed, give primitive pairs \copyformula{0028006E00B2002B0031002C006E0029}{(n^2+1,n)} up to a fixed unimodular change of basis. The lengths and the distances from any prescribed slope tend to infinity. By the Montesinos trick this is filling \(X\), and the deck involution extends. On the piece \(Q\) at \(T\), hyperbolic Dehn filling applies if \(Q\) is hyperbolic. Otherwise \(Q\) has another boundary since it leads to \(P\). A Seifert filling at large fiber distance adds a high-order cone point with negative resulting orbifold Euler characteristic, retaining incompressible boundary and the same other fiber slopes. The two-boundary planar case with no old cones would be a product and is excluded. The resulting cover \copyformula{00592099}{Y_n} is irreducible with a hyperbolic piece, hence the new alternating link is prime nonsplit. The marked \(P\) either persists or becomes its corresponding partial filling.

The maximum number of tori strictly decreases. A maximum system in \copyformula{00592099}{Y_n} can include the JSJ tori by canonicity. The additional tori are vertical in Seifert pieces with boundary, since a closed horizontal surface cannot cover a base with boundary. Hence the system avoids the core of the new filling, whether hyperbolic or an exceptional fiber. Drill the core. The tori remain incompressible and nonparallel in \(X\) and none is parallel to \(T\) since it would compress after filling. They remain incompressible on restoring the other side by injectivity along \(T\). A new parallelism involving the other side would put \(T\) inside a torus product and make it parallel to a boundary there. Adding \(T\) thus increases the count by at least one. These are the usual JSJ and vertical torus properties, as in \href{https://pi.math.cornell.edu/~hatcher/3M/3Mfds.pdf}{Hatcher, Chapter 1}~\cite{Hat}.

If \(P\) persists, apply induction to the same marked hyperbolic piece. Otherwise \(P\) is the hyperbolic piece incident to the filling torus \(T\) on the retained side \(X\). We give the details showing that passage to partial fillings cannot erase the difference of the fixed outer classes in question.

\needspace{3\baselineskip}\noindent \textbf{Marking and induction parameter.} The setting is a closed orientable irreducible alternating cover \(Y\), with a hyperbolic piece \(P\), deck restriction \(a\) and orientation-preserving isometry \(c\) centralizing \(a\). The isometry \(c\) acts identically on integral first homology, fixes the cusps individually and induces \(I\) on each peripheral lattice. We use the incompressible visible cut \(T\), alternating fillings \copyformula{00592099}{Y_n} of \(X\) and surviving hyperbolic pieces established above. Write \(t\) for the maximum cardinality of a disjoint family of pairwise nonparallel incompressible tori.

The marked group of \(P\) is taken up to conjugacy in the original splitting, then in the equivariant splitting on the retained side, as above. A hyperbolic vertex group fixes its vertex and no incident edge in the splitting tree, since it is nonabelian and the edge groups are abelian. Hence it is self-normalizing in the ambient manifold group. Two inner adjustments preserving that vertex group give the same outer restriction. In the cut system remove product collars when identifying the incident cusp. Use the identification so obtained for the whole sequence of fillings. Only the alternating branch action must be realized on \(X\). The auxiliary \(c\) lives on \(P\).

To detail strict descent, a maximum family in \copyformula{00592099}{Y_n} cuts it into atoroidal pieces. An incompressible torus in a cut component which is not boundary parallel could be added, by injectivity under gluing. Any parallelism to a previous torus would already make it boundary parallel in the cut component, by taking the nearest old level in the product. Taking a minimal subfamily giving atoroidal or Seifert pieces and applying JSJ uniqueness therefore lets us isotope the family to contain the prescribed JSJ tori. See \href{https://pi.math.cornell.edu/~hatcher/3M/3Mfds.pdf\#page=16}{Hatcher, Proposition 1.7, Corollary 1.8 and Theorem 1.9}.

A hyperbolic filling core misses that family because it lies inside an atoroidal hyperbolic piece. For a large-distance Seifert filling the core is an exceptional fiber. In a Seifert piece with boundary put the extra tori into vertical position, one at a time by cutting along those already placed. The cut components inherit Seifert structures with boundary, so a closed horizontal surface is impossible. Vertical tori use regular fibers and miss the exceptional core, by \href{https://pi.math.cornell.edu/~hatcher/3M/3Mfds.pdf\#page=21}{Hatcher, Proposition 1.12}. Here every Seifert piece has boundary because \copyformula{00592099}{Y_n} has a hyperbolic piece. In the closed hyperbolic case the family is empty.

Drilling recovers \(X\) up to a collar. The family stays incompressible and nonparallel because any compression or parallelism in \(X\) would persist in \copyformula{00592099}{Y_n}. A member parallel to \(T\) would compress in \copyformula{00592099}{Y_n}. On restoring the discarded side, \copyformula{03C020810058}{\pi _1X} injects by the incompressibility of \(T\) on both sides. A product between old members meeting the discarded side must contain \(T\) in its interior. An incompressible torus inside \copyformula{005400B2002000D700200049}{T^2 \times  I} is parallel to a level, as also follows by verticality over an annulus. This would make a member parallel to \(T\) on the \(X\) side. A product directly from a member to \(T\) is likewise excluded. Thus \copyformula{0074002800590029002022650020007400280059209900290020002B00200031}{t(Y) \geq  t(Y_n) + 1}. This comparison uses a maximum family, even when \(T\) was not canonical.

\needspace{3\baselineskip}\noindent \textbf{Marked partial filling.} Suppose now \(P\) is filled. Set \(M = \operatorname{int}P\), \copyformula{00470020003D002003C020810028004D002C00780029}{G = \pi _1(M,x)}, and let \copyformula{03C1}{\rho } be the holonomy of its oriented complete finite-volume metric \(h\) in a fixed frame, with image \copyformula{0393}{\Gamma } in \copyformula{00500053004C2082002821020029}{\mathrm{PSL}_2(\mathbb{C})}. For any chosen cusp \(T\), let \copyformula{00732099}{s_n} be primitive slopes escaping every finite set up to sign. Keep every other cusp complete. The slopes above qualify because \copyformula{0028006E00B2002B0031002C006E0029}{(n^2+1,n)} is primitive and escapes in any fixed integral basis. The natural map \copyformula{00712099}{q_n} from \(G\) onto \copyformula{004720990020003D002003C020810028004D2099002C00780029}{G_n = \pi _1(M_n,x)} for the completed partial filling has kernel the normal closure of \copyformula{00732099}{s_n} by van Kampen. Paths to \(T\) and sign of the generator do not affect this kernel.

For all sufficiently large \(n\) the manifolds \copyformula{004D2099}{M_n} are complete hyperbolic of finite volume. There are faithful holonomies \copyformula{03C32099}{\sigma _n} of \copyformula{00472099}{G_n} for which the composites \copyformula{03C120990020003D002003C3209900202218002000712099}{\rho _n = \sigma _n \circ  q_n} converge pointwise to \copyformula{03C1}{\rho } and the subgroups \copyformula{039320990020003D002003C12099002800470029}{\Gamma_n=\rho_n(G)} converge geometrically to \copyformula{0393}{\Gamma } in the very same coordinates. Here the subgroups are viewed as closed subgroups of \copyformula{00500053004C2082002821020029}{\mathrm{PSL}_2(\mathbb{C})}.

Indeed, identify \(G\) with \copyformula{0393}{\Gamma } by \copyformula{03C1}{\rho }. Take one representative of each maximal rank-two cusp subgroup of this torsion-free finite-covolume Kleinian group. \href{https://msp.org/agt/2012/12-3/agt-v12-n3-p03-p.pdf\#page=2}{Liu, \S{}2.1, pp. 1302--1303}~\cite{Liu} uses tuples of primitive or zero elements and the ordinary quotient epimorphisms. Put \copyformula{00732099}{s_n} in the chosen coordinate and zero elsewhere. Each coordinate has no bounded subsequence consisting of primitive elements. In the filled coordinate this follows from escape. In every other coordinate there are no primitive terms. Thus the finite primitive exclusions are eventually avoided and the stronger conclusion in the paragraph immediately before Theorem 2.1 applies, with limit the inclusion of \copyformula{0393}{\Gamma }. \href{https://msp.org/agt/2012/12-3/agt-v12-n3-p03-p.pdf\#page=5}{The opening proof of Lemma 3.2, p. 1305} describes the joint convergence of the maps and their images. We use this formulation of Thurston's theorem, without the extended-filling factorization of that lemma.

\needspace{3\baselineskip}\noindent \textbf{Direct check of the common normalization.} Here is a derivation to specify the image limit independently of terminology. \href{https://www.numdam.org/item/AST_2001__272__179_0.pdf\#page=2}{Boileau--Porti, Appendix B.1, pp. 179--180}~\cite{BP} use the one-point compactification of the coefficient plane at each cusp. Their \copyformula{221E}{\infty } at an unfilled end corresponds to Liu's zero. The chosen primitive pairs run to \copyformula{221E}{\infty }, while all other entries equal \copyformula{221E}{\infty }. By \href{https://www.numdam.org/item/AST_2001__272__179_0.pdf\#page=6}{B.1.8--B.1.10, p. 183} the deformation parameters tend to zero. \href{https://www.numdam.org/item/AST_2001__272__179_0.pdf\#page=7}{Lemma B.1.13, p. 184} gives equivariant developing maps \copyformula{00442099}{D_n} on the fixed universal cover of \(M\) converging to \(D\) in \copyformula{004300B9}{C^1} on compact sets. \href{https://www.numdam.org/item/AST_2001__272__179_0.pdf\#page=8}{Claim B.1.14, pp. 185--186} identifies each unchanged end as complete and the primitive completion as adding the ordinary core with the prescribed meridian. See also \href{https://arxiv.org/pdf/math/9901045\#page=1}{Petronio--Porti, Theorem 0.1(1)}~\cite{PP}.

Consequently the deformed metric \copyformula{00682099}{h_n} on the same open \(M\) is the restriction from \copyformula{004D2099}{M_n} off that core, with inclusion giving \copyformula{00712099}{q_n}. Work in \copyformula{00500053004C2082002821020029}{\mathrm{PSL}_2(\mathbb{C})} throughout, so any signs from lifts of holonomy disappear. Fix a lift of \(x\). By postcomposing \copyformula{00442099}{D_n} with isometries tending to the identity we can place its value at that lift at the fixed point \copyformula{006F0020003D002000440028007803030029}{o=D(\tilde{x})}, with compatible oriented frames. For instance orthonormalize a fixed frame at \(x\) for the varying metrics and match its developed frame to the limiting one. The developing map of the completion restricted and lifted from \(M\) agrees with this normalization by uniqueness of a developing map given its frame. Hence its restricted equivariance is precisely that of \copyformula{03C120990020003D002003C3209900202218002000712099}{\rho _n = \sigma _n \circ  q_n}. Equivariance and \copyformula{004300B9}{C^1} convergence on a lift of \(x\) and on each fixed translate give pointwise convergence of the isometries \copyformula{03C12099002803B30029}{\rho _n(\gamma )} to \copyformula{03C1002803B30029}{\rho (\gamma )}, since an oriented frame and its image determine the isometry.

Every element of \copyformula{0393}{\Gamma } is thus approximated by elements of \copyformula{03932099}{\Gamma _n}. Conversely, take any subsequence with \copyformula{0067209900202208002003932099}{g_n \in  \Gamma _n} converging to \(g\) in \copyformula{00500053004C2082002821020029}{\mathrm{PSL}_2(\mathbb{C})}. Bound \copyformula{00640028006F002C00672099006F0029}{d(o,g_no)} by \(R > 0\). Project the segment from \(o\) to \copyformula{00672099006F}{g_no} to obtain a based loop in \copyformula{004D2099}{M_n} of length at most \(R\), with the convention that a lifted loop for \copyformula{03B3}{\gamma } ends at \copyformula{03C12099}{\rho _n}(\copyformula{03B3}{\gamma })\(o\). Choose a compact truncation \(K\) in \(M\) containing \(x\) in its interior with \(h\)-distance from \(x\) to \copyformula{2202004B}{\partial K} greater than \(2R + 1\). This is possible by completeness and cusp exhaustion. Compact \copyformula{004300B9}{C^1} convergence of the developing maps gives uniform convergence of the metric tensors on \(K\), by using finitely many local lifts. Thus \copyformula{00682099}{h_n}-length on \(K\) is at least half \(h\)-length for large \(n\).

The loop cannot exit \(K\) in \copyformula{004D2099}{M_n}. Its first segment reaching \copyformula{2202004B}{\partial K} would already have length greater than \(R\). This uses the embedded copy of \(K\) in the completion and makes no assumption about a return path through a thin tube. The loop on the original \(M\) therefore has \(h\)-length at most \(2R\). Only finitely many based classes in \(G\) have such representatives, since the \copyformula{03C1}{\rho }-orbit of \(o\) meets the closed \(2R\)-ball in finitely many points and its stabilizer is trivial. On a further subsequence, a fixed \copyformula{03B30020220800200047}{\gamma  \in  G} represents the loop, so \copyformula{006720990020003D002003C12099002803B30029}{g_n = \rho _n(\gamma )} tends to \copyformula{03C1002803B30029}{\rho (\gamma )}. Thus \(g\) belongs to \copyformula{0393}{\Gamma }. These two sequential conditions give the asserted geometric convergence without any second conjugation of the groups.

\needspace{3\baselineskip}\noindent \textbf{Passage of symmetries.} Both \(a\) and \(c\) preserve the slope up to sign, with peripheral matrices \copyformula{22120049}{-I} and \(I\) respectively. Their automorphisms preserve ker \copyformula{00712099}{q_n} in both directions and descend to outer classes \copyformula{00612099}{a_n} and \copyformula{00632099}{c_n}. This descent is a homomorphism on the kernel-preserving subgroup of \(\mathrm{Out}(G)\), because an inner change descends to an inner change. The alternating tangle replacement extends the original deck restriction, so its class on the filled piece is \copyformula{00612099}{a_n} by naturality and surjectivity of \copyformula{00712099}{q_n}. The \(c\) action extends over the solid torus since it preserves the meridian, and no extension to the discarded side is required. Both filled classes are represented by orientation-preserving isometries by rigidity.

Thus \copyformula{00632099}{c_n} centralizes \copyformula{00612099}{a_n}, fixes each remaining cusp with peripheral matrix \(I\) and acts identically on \copyformula{004820810028004D2099002C21240029}{H_1(M_n,\mathbb{Z})}, the last by surjectivity. Peripheral inclusions on surviving cusps are the original ones followed by \copyformula{00712099}{q_n}, up to base paths. These are complete cusps and their maximal parabolic groups are self-normalizing in the lattice. By strict descent and the inductive claim, \copyformula{00632099}{c_n} equals 1 or \copyformula{00612099}{a_n}. The closed case uses the closed hyperbolic assertion. For a persistent piece the same reasoning uses its unchanged restriction and no quotient.

\needspace{3\baselineskip}\noindent \textbf{The limiting conjugator.} If \(c\) is neither 1 nor \(a\), pass to an infinite subsequence and choose one fixed automorphism \(u\) representing \(c\) or \copyformula{0061207B00B90063}{a^{-1}c} whose induced filled class is inner throughout it. For each such \(n\) there is a single \copyformula{0067209900202208002003932099}{g_n \in  \Gamma _n} with \copyformula{03C120990028007503B300290020003D002000672099002003C12099002803B30029002000672099207B00B9}{\rho _n(u\gamma ) = g_n \rho _n(\gamma ) g_n^{-1}} for every \copyformula{03B30020220800200047}{\gamma  \in  G}. Indeed apply \copyformula{03C32099}{\sigma _n} to an inner conjugator in \copyformula{00472099}{G_n}.

Choose two elements with independent loxodromic \copyformula{03C1}{\rho }-images, possible in a finite-covolume nonelementary lattice. Their images under \(u\) still have four distinct endpoints because the complete class of \(u\) comes from an isometry. For large \(n\) the four relevant matrices remain loxodromic. Take the ordered attracting and repelling points of the first element and the attracting point of the second. Both this triple and the corresponding \(u\)-triple converge to triples of distinct points by algebraic convergence. The unique Möbius map between ordered distinct triples varies continuously, as is seen by sending each triple to \copyformula{00280030002C0031002C221E0029}{(0,1,\infty )}. It equals \copyformula{00672099}{g_n}, so \copyformula{00672099}{g_n} converges.

The image-limit argument above places the limit in \copyformula{0393}{\Gamma } itself, say \copyformula{00670020003D002003C1002803B70029}{g = \rho (\eta )}. Passing to the limit for each fixed \copyformula{03B3}{\gamma } gives \copyformula{03C10028007503B300290020003D002003C1002803B703B303B7207B00B90029}{\rho (u\gamma ) = \rho (\eta \gamma \eta ^{-1})}. Faithfulness makes \(u\) inner, contradicting the choice of \(c\). This proves the induction.

Now the product \(ab\) of two branch isometries on \(P\) satisfies the homology and cusp conditions. Its even-order half-power would contradict the centralizer conclusion, so a power of \(ab\) conjugates \(a\) to \(b\) and has peripheral matrices \(I\). By \S{}4 this gives actual piece conjugacies with the required marking.

\needspace{5\baselineskip}\section{Seifert pieces with boundary}

Let \(V\) be a Seifert component with \(b\) boundary tori. It is neither a solid torus nor a torus product. The first Betti number is at least \(b\) by half lives, half dies, and equality holds on every piece by summing over the tree and applying Mayer--Vietoris to the rational homology sphere. An orientable base of genus \(g\) gives rank \(2g+b\), a nonorientable one of genus \(k\) gives \copyformula{006B002B006222120031}{k+b-1} since the fiber is then torsion. Thus the base capped off is \copyformula{005300B2}{S^2} or \copyformula{0052005000B2}{\mathbb{R}\mathrm{P}^2}.

Each involution preserves the regular fiber up to free homotopy and reversal because it has matrix \copyformula{22120049}{-I} at the boundary. By Meeks--Scott Theorem 2.2 (\href{https://www.numdam.org/item/AFST_2010_6_19_3-4_589_0.pdf\#page=7}{as stated by Souto}~\cite{Sou}) it preserves a fibration homotopic to the given one. The piece is compact, orientable, irreducible, with infinite group and no two-sided projective plane. Use \href{https://math.ou.edu/~dmccullough/research/pdffiles/cm.pdf\#page=61}{boundary fibering uniqueness, Theorem 2.8.1 and Lemma 2.8.5}~\cite{CM} to take these fibrations by isotopies to the same fibration. For the orientable twisted interval bundle \(N\) over the Klein bottle specifically choose the disk with two order-two cone points. Its regular fiber generates the center, distinguishing it from the Möbius-band fibration. Thus the homotopy requirement selects the correct isotopy class even there.

On the base every boundary is acted on by a reflection, so cap equivariantly by reflected disks. The abelianized orbifold base group is a quotient of \copyformula{0048208100280056002C21240029}{H_1(V,\mathbb{Z})}. It inherits negation. Each cone loop generates an independent cyclic summand of exactly its multiplicity, since one ordinary boundary generator can be eliminated. Thus the involution fixes all cones individually.

\needspace{3\baselineskip}\noindent \textbf{Orientable base.} The capped involution on \copyformula{005300B2}{S^2} is reflection, with all cone points and capped holes on its mirror. Drill invariant disks around the cones as well. Use the same disk neighborhoods for both actions after base isotopies lifted to the bundle. Fix a common section on this punctured surface. Give each action an invariant fiber metric and parametrize fibers by normalized length from the section. This reparametrization is isotopic to identity by interpolation of increasing based lifts. In product coordinates the action is \((x,t) \mathrel{\BeginAccSupp{method=hex,unicode,ActualText=21A6}\mapsto\EndAccSupp{}} (r x, \varphi (x) - t)\) with \(t\) modulo one. Its square implies \copyformula{03C6002800720020007800290020003D002003C6002800780029}{\varphi (r x) = \varphi (x)}, so the phase factors through the quotient disk with boundary indentations. It has an invariant real lift. Rotating by minus half the lift conjugates to the product reflection, with no boundary shear.

If the cyclic orders of all labeled features agree up to reversal, map one half-disk to a matching half-disk and reflect the map to the other half, choosing sides to preserve orientation. Lift by the product map, with matrix \(I\) in the common section and fiber marking. This boundary conjugacy preserves the drilled meridians. We show that it extends equivariantly over the exceptional neighborhoods.

\needspace{3\baselineskip}\noindent \textbf{The local extension.} Work in a cyclic fibered chart with generator \(D\) taking \((z,t)\) to \copyformula{00280065007800700028003203C00069002F00640029007A002C0074002B0065002F00640029}{(\exp(2\pi i/d)z,t+e/d)}, with \(d\) and \(e\) coprime and \(t\) modulo one. The fiber-preserving reflection lifts to this chart since the subgroup generated by the regular fiber is preserved. Choose the lift \(R\) fixing a chosen lift of a mirror ray on the base. Its square covers the identity and fixes the ray on the base disk. Only the identity deck transformation does that. The base orientation is reversed, so \(R\) conjugates \(D\) to its inverse. The lifts generate a finite dihedral group.

Average a metric on the base disk over this group and use exponential coordinates at the center, shrinking the chart if necessary. The base actions are a rotation and a reflection. Average a metric on the total chart as well. The planes orthogonal to the fibers give an invariant horizontal distribution. Identify each fiber with the central one by horizontal transport along its radial segment. The transport is equivariant because the group carries radial segments to radial segments and preserves the distribution. Thus every lift acts in these coordinates by its base map and a single, constant map of the central circle.

Use normalized invariant length on that circle. The shift of \(D\) is \(e/d\), as its rotation number is unchanged by the oriented reparametrization. Take a fixed point of the circle reflection \(R\) as origin and the mirror as the real axis. Then \(R\) conjugates \(z\) and negates \(t\). In polar coordinates with angle \copyformula{03B8}{\theta } modulo one, choose \(j\) with \copyformula{006A00650020226100200031}{je\equiv 1} modulo \(d\). On the quotient the radius, \copyformula{03B8002022120020006A0074}{\theta  - jt} and \(dt\) give solid-torus coordinates, with the angular variable collapsed at radius zero. In fact these coordinates identify precisely the \(D\)-orbits. The descended reflection negates both angles. This is the standard elliptic involution of the solid torus.

For clarity, the extension can be made directly. Use meridian--longitude angles \((u,v)\) on the two model boundaries. A meridian-preserving boundary conjugacy has linear part \((u,v)\mathrel{\BeginAccSupp{method=hex,unicode,ActualText=21A6}\mapsto\EndAccSupp{}}(\alpha u+kv,\beta v)\), with signs \copyformula{03B1}{\alpha }, \copyformula{03B2}{\beta } and integer \(k\). Add the half-period translation given by the image of the origin. This affine map commutes with negation and extends over the solid torus by the same formula at each radius, since the angle \(u\) collapses on the core. The discrepancy with the prescribed boundary map commutes with negation, acts trivially on homology and fixes the origin. By the four-point kernel calculation in \S{}8 below, which is independent of the piece comparison, it descends to a map isotopic to the identity relative to the marked points. The isotopy lifts starting at the identity. Its endpoint must be the discrepancy itself, since the other lift has matrix \copyformula{22120049}{-I}. Apply the lifted isotopy in a collar.

To interchange two consecutive features, enclose them and just their mirror segment by an invariant disk on the capped base. Its frontier lifts to a torus with involution \((u,t) \mathrel{\BeginAccSupp{method=hex,unicode,ActualText=21A6}\mapsto\EndAccSupp{}} (-u,-t)\) in the product coordinates. Reglue by \((u,t) \mathrel{\BeginAccSupp{method=hex,unicode,ActualText=21A6}\mapsto\EndAccSupp{}} (u+1/2,t)\). This exchanges the two ends of the mirror segment, reversing the order inside. It is isotopic to identity upstairs, via a collar adjustment, and is a Conway mutation downstairs. All subtrees at labeled holes travel with those holes and retain their original peripheral identification. These transpositions realize all required orders. Appendix A applies to each such mutation. For at most three features all orders already agree up to reversal.

\needspace{3\baselineskip}\noindent \textbf{Nonorientable base.} The capped \copyformula{0052005000B2}{\mathbb{R}\mathrm{P}^2} involution has a projective line of fixed points and an isolated fixed point. Indeed lift the finite group to the two-sphere, uniformize an invariant metric and use the round model, in which the free deck action is antipodal and the nontrivial projective involution comes from reflection. Capped hole disks can be shrunk equivariantly along the fixed line. The isolated point cannot be a cone. Otherwise take a transverse projective line through it meeting the mirror in a free gap and avoiding the other cones and holes. The involution reverses this line. Detour around the isolated point in a small disk. The sum of this oriented loop and its involute is the small cone loop up to sign, since the detours occupy opposite semicircles. This contradicts negation and independence of that cone loop.

Take a thin invariant Möbius neighborhood of such a line avoiding all features. Its frontier has a reflection. The inverse-image torus has elliptic action since total orientation is preserved. It cuts off \(N\), leaving a planar base on the other side. The torus projects to an embedded sphere with four marked points, so the new quotients are still punctured three-spheres and \S{}2 applies. The bare Möbius case was already handled as \(N\). To align the two cuts, carry one Möbius neighborhood to the other by a homeomorphism of the base preserving the labeled features, obtained by matching the planar complements and extending over the Möbius bands. After drilling the cones there is a section since the base retracts onto a graph. With this common section the circle bundle is the orientation-line circle system, modeled on the orientation double cover times a circle modulo \copyformula{00280078002C007400290020223C00200028006400650063006B00200078002C221200740029}{(x,t) \sim  (\operatorname{deck}x,-t)}. Lift the base map by its orientation lift and the identity on the circle upstairs. This preserves total orientation and acts by \copyformula{00B10049}{\pm I} on every old boundary in the common section and fiber coordinates. It also extends over each exceptional filling because the meridian is preserved up to sign. Conjugate one action by this map to align the extra cutting tori. Compare the two sides by the planar and \(N\) arguments. No isotopy of arbitrary crosscap curves relative to the marked points is presumed.

\needspace{5\baselineskip}\section{Reassembly}

Work in the common marked manifold, with the original JSJ tori aligned by isotopy. Crosscap alignment may change old boundary comparisons by \copyformula{00B10049}{\pm I}. The transpositions in \S{}7 are actual mutations, with identification upstairs supported in collars. We now have orientation-preserving piece conjugacies with matrices \copyformula{00B10049}{\pm I} on each identified boundary, old or new. At an edge of the tree let \(g\) and \(h\) be the two lifted boundary comparisons expressed on the same source and target tori using the actual seam identifications. Then \copyformula{0068207B00B90067}{h^{-1}g} commutes with the elliptic involution and induces \copyformula{00B10049}{\pm I}. Transport through any gluing matrix leaves a scalar matrix unchanged.

The descended discrepancy on the sphere with four marked points is in the kernel of the lift action to \copyformula{00500053004C00280032002C21240029}{\mathrm{PSL}(2,\mathbb{Z})}. This kernel consists of the identity and three half-period translations modulo the elliptic involution, see Farb--Margalit, A Primer on Mapping Class Groups~\cite{FM}, \S{}2.2. Indeed the permutation on the four points is affine with the lift matrix reduced modulo two as linear part. Remove a translation. The remaining pure map fixes every slope curve, since essential curves are parametrized by slopes up to sign. Fixing one such curve leaves just powers of its twist in the pure group, and fixing a transverse curve kills that power. The three nontrivial translations are the Conway half-turns.

Reglue by these maps downstairs and absorb the remaining isotopies into collars. The piece maps now glue to an equivalence of branch pairs. Each regluing is on a sphere in \copyformula{005300B3}{S^3} and may be done successively carrying the remaining spheres along. By Appendix A, every nonidentity discrepancy preserves alternatingness. The identity requires only the collar isotopy. Thus \(B\) is alternating. The proof uses the matrix comparisons to deduce the mutations. It never assumes that common covers generally give mutants.

\needspace{5\baselineskip}\section{Closed nonspherical Seifert covers}

Ordinary and generalized Montesinos descriptions must be distinguished here. Compare \href{https://msp.org/pjm/2002/202-2/pjm-v202-n2-p10-s.pdf\#page=3}{Mecchia--Reni}~\cite{MR} and \href{https://msp.org/gtm/2008/14/gtm-2008-14-007p.pdf\#page=17}{Boileau--Weidmann, p. 121}~\cite{BW}. We give the comparison directly.

Let \(Y\) be closed Seifert, irreducible, nonspherical and a rational homology sphere as in \S{}1. It has infinite fundamental group. Its base has underlying \copyformula{005300B2}{S^2} or \copyformula{0052005000B2}{\mathbb{R}\mathrm{P}^2} by the surjection on rational first homology of the underlying surface. The low-complexity exceptions of \href{https://msp.org/pjm/2019/301-1/pjm-v301-n1-p10-p.pdf\#page=30}{Kuperberg, Theorem 6.3}~\cite{Kup} are spherical, reducible or have positive first Betti number. For the particular double of the twisted interval bundle in item 4 of that theorem, the alternative fibration onto a Klein bottle ensures positive first Betti number. Thus fibrations are equivalent by some homeomorphism. We may mirror the quotient branch if the identifying map reverses orientation.

By \href{https://arxiv.org/pdf/math/9610220\#page=25}{Jiang--Wang--Wu, Corollaries 3.12 and 4.6}~\cite{JWW} there is just one isotopy class here, except for the Euclidean manifold over \copyformula{0052005000B200280032002C00320029}{\mathbb{R}\mathrm{P}^2(2,2)} where there are exactly three. An involution permuting three classes fixes one. Consequently each involution separately preserves some fibration up to homotopy. Apply \href{https://www.numdam.org/item/AFST_2010_6_19_3-4_589_0.pdf\#page=7}{Meeks--Scott, Theorem 2.2, as quoted by Souto} as in \S{}7. We obtain an actual invariant fibration for each action. Identify them by the preceding equivalence, which suffices since there is no external boundary marking in this closed case.

\needspace{4\baselineskip}\subsection{\texorpdfstring{Base \copyformula{005300B2}{S^2}}{Base S2}}

The alternative preserving base and fiber orientations would give a Seifert link, already excluded by \S{}1. Indeed any fixed point then lies on a pointwise fixed fiber, by the finite orientation-preserving action on that fiber. The quotient inherits a circle Seifert fibration with those fibers among its leaves. Locally the finite lifts in a fibered disk chart are rotations on the base and preserve circle orientation. One may choose an invariant horizontal distribution and identify fibers by radial transport, using normalized length on the central fiber. In these coordinates the lifts act by rotations on the two factors. Dividing out the subgroup fixing the central fiber pointwise just divides the disk by rotations. The remaining cyclic action is free by its circle coordinate. This proves the local assertion including an exceptional central fiber.

The base action therefore reverses orientation and has fixed points because the deck action does. It is a reflection. The underlying quotient base is a disk. No two cone points can be exchanged. Otherwise their pair gives one ordinary Seifert neighborhood of multiplicity \(d > 1\) over an interior small disk in the quotient, since the original two neighborhoods are exchanged. Project the complement of this solid torus in \copyformula{005300B3}{S^3} to the annular remainder of the quotient disk and take winding modulo \(d\). This sends the meridian to zero and a section on the torus to one. It extends to a surjection of \copyformula{03C020810028005300B30029}{\pi _1(S^3)} onto \copyformula{2124002F0064}{\mathbb{Z}/d}, impossible. This argument uses the underlying projection, continuous also over the mirror.

All cones thus lie on the mirror. Drill the same labeled exceptional neighborhoods for both actions, aligning small base disks by isotopies. The common section on the drilled sphere retains the actual meridian slope on every boundary, including all Euler-number information. Apply the planar reflection, phase removal and order changes of \S{}7, then the equivariant solid-torus extensions. The result follows as in \S{}8, applying Appendix A at each mutation.

\needspace{4\baselineskip}\subsection{\texorpdfstring{Base \copyformula{0052005000B2}{\mathbb{R}\mathrm{P}^2}}{Base RP2}}

A trivial base action would yield a map from the quotient \copyformula{005300B3}{S^3} onto \copyformula{0052005000B2}{\mathbb{R}\mathrm{P}^2} surjecting on fundamental groups, since a representative loop avoiding the cones lifts and can be closed within the connected fiber. So there is a fixed projective line and an isolated fixed point as in \S{}7. The abelianized orbifold group has a crosscap generator \(x\), cone loops \copyformula{00631D62}{c_i} of orders \copyformula{00641D62}{d_i}, and one further relation \copyformula{003200780020002B002022111D62002000631D620020003D00200030}{2x+\sum_i c_i=0} after choosing local signs. The cone subgroups still form an embedded direct sum, because a nonzero multiple of the last relation has nonzero \(x\)-coordinate before imposing it. The group is a quotient of integral first homology upstairs. Negation therefore fixes the cone points individually and the transverse detour in \S{}7 excludes a cone at the isolated point.

There are at least two cones by the low-complexity exclusions. Drill them for the common section. The invariant transverse Möbius neighborhood of \S{}7 splits off \(N\), the twisted interval bundle. Its frontier lifts to an elliptic torus, so its quotient is an embedded sphere separating two balls. Match the extra cuts by the orientation lift on the drilled base as in \S{}7. On all drilled tori this preserves meridians up to sign and extends over their solid tori. Compare the remaining disk with cones by the planar method and \(N\) by its central disk fibration. The discrepancy on their common torus descends to a mutation by \S{}8, covered by Appendix A. This also covers the Euclidean exception without requiring a simultaneous invariant fibration or an isotopy between the two initial choices.

\clearpage\appendix\renewcommand{\thesection}{Appendix A}\section{Alternatingness under marked Conway mutations}

\needspace{5\baselineskip}\smallskip\noindent\begingroup\color{ink}\textbf{Lemma A.} Let \(L\) be a prime nonsplit alternating link in \copyformula{005300B3}{S^3}. Let \(F\) be a sphere meeting \(L\) transversely in four points. Regluing at \(F\) by any of the three Conway half-turns gives a link admitting an alternating diagram. No orientations, marked components, restrictions on internal closed components or alternating diagram for the output are assumed. The part at issue is the hidden sphere. We check the hypotheses at each successive seam.\par\endgroup\smallskip

\needspace{4\baselineskip}\subsection{The normal form and its use}

\href{https://arxiv.org/pdf/1103.0487}{Greene, pp. 1 and 4} uses transverse four-point spheres and preservation of alternation. His Theorem 1.1 starts with two connected reduced alternating diagrams. It cannot supply an alternating diagram for the unknown branch. \href{https://people.mpim-bonn.mpg.de/stavros/publications/printed/flag_algebras_and_the_stable_coefficients_of_the_jones_polynomial.pdf\#page=7}{Stavros Garoufalidis, Sergey Norin and Thao Vuong, \S{}2.3, p. 171}~\cite{GNV} attribute a reduction of a hidden mutation to two visible ones to Bonahon and Greene. Their paragraph gives no sequence of marked moves. We need preservation, with no bound on the number of visible operations.

\href{https://doi.org/10.1016/0040-9383(84)90023-5}{Menasco}~\cite{Men} assumes incompressibility, pairwise incompressibility and positive meridional boundary count in Theorem 3 on pp. 37--40. Lemma 1, case (3), permits isotopy. The stated part (b) is a genus conclusion. Its proof on pp. 42--43 gives \copyformula{00502074}{P^4} or two \(\mathrm{PSPS}\) words at each level for four punctures, then the Borromean description with four arbitrary two-strand inserts. The description accompanying Fig. 9 can be compared with the diagrams in the following works.

\href{https://msp.org/pjm/1991/151-2/pjm-v151-n2-p09-s.pdf\#page=5}{Thistlethwaite, Definition 2.4}~\cite{Thi} excludes a trivial tangle on either side in the link case. \href{https://msp.org/pjm/1991/151-2/pjm-v151-n2-p09-s.pdf\#page=8}{Pp. 322--323, Fig. 3(ii)} applies to the specified sphere up to parallelism in the pair. Figure 3(iii) is a different projection, with two extra crossings and no assumption of alternation. We use Fig. 3(ii) directly. \href{https://arxiv.org/pdf/1906.06571\#page=3}{Hass--Thompson--Tsvietkova, Lemma 2.1} and \href{https://arxiv.org/pdf/1906.06571\#page=5}{proof of Proposition 3.2, Fig. 3} describe the normal position and four pieces. Use the lower panel of \href{https://arxiv.org/pdf/1906.06571\#page=4}{Fig. 2} for incidence only. Rationality of all four is special to their pseudo-Montesinos case. See also \href{https://arxiv.org/pdf/1910.13131\#page=14}{Champanerkar--Kofman--Purcell, Fig. 4}.

In particular \href{https://arxiv.org/pdf/1906.06571\#page=1}{Hass--Thompson--Tsvietkova, p. 1} explicitly allow additional components disjoint from the sphere. \href{https://msp.org/pjm/1991/151-2/pjm-v151-n2-p09-s.pdf\#page=3}{Thistlethwaite, p. 318} uses a proper one-manifold. We use Menasco's surface hypotheses below. The proof does not require the existence of a different visible sphere, an alternating tangle diagram on each side or simultaneous normal positions for several spheres.

\needspace{4\baselineskip}\subsection{Which marked operation is meant}

\needspace{3\baselineskip}\noindent \textbf{Identifying the class.} For the double cover of \(F\) branched at these four points, the projective homology action on the torus has kernel of order four, the descents of the four half-period translations including zero. See Farb--Margalit, A Primer on Mapping Class Groups~\cite{FM}, \S{}2.2, Propositions 2.6--2.7, pp. 55--57, and the argument in \S{}8 above. Their permutations are distinct because the branch points correspond to the four points of order dividing two. Each orientation-preserving half-turn in question lifts since meridian parity is preserved. Choose the lift fixing a preimage of an unbranched fixed point. Its square is a deck map fixing that preimage, hence the identity. An integral determinant-one matrix squaring to the identity is \copyformula{00B10049}{\pm I}, by diagonalizability over the rationals and the determinant. Thus the three rotations used below lie in that kernel. This also applies to any input Conway half-turn under arbitrary transport to a normal representative.

Conjugation by a marking change preserves the kernel, even if orientations are reversed. Inside the kernel the permutation specifies the class uniquely. This is what excludes an undetected pure twist. An isotopy between representatives induces a collar adjustment because the marked points have constant images throughout. The four points are unframed. If the given labels are transported by \(h\), read the permutations below back as \copyformula{0068207B00B900670068}{h^{-1}gh}.

\needspace{4\baselineskip}\subsection{Domain of the hidden argument}

Choose a reduced alternating projection. The link is prime and nonsplit. If the punctured \(F\) is incompressible, it is also pairwise incompressible in Menasco's sense. Indeed a disk meeting the link once and otherwise disjoint from \(F\) has boundary dividing the capped \(F\) into disks with odd numbers of punctures, by the even intersection count of a sphere with a link. Hence one of those disks has one puncture. Menasco's case (3) therefore applies with \(n = 4\). In the \copyformula{00502074}{P^4} case the sphere is visible. In the two-\(\mathrm{PSPS}\) case use the construction below. We do not apply the surface theorem to a compressible sphere.

To see the scope at a compressible seam, a compressing disk on one side divides its four ends two and two by the same parity argument. Cutting that ball along the disk produces two balls each containing one proper arc and possibly closed components. Retain each such piece inside a slightly smaller ball meeting the link twice, leaving just short end collars. Replace each retained piece by a trivial arc for the moment. The resulting two arcs in the original ball form an unmarked trivial tangle. They lie on opposite sides of the disk and are individually boundary parallel there.

Every Conway class extends over this trivial tangle. Put two parallel chords at the sides of a rectangle in a round ball. The two in-plane symmetry axes through opposite side midpoints and the perpendicular axis give the three classes. Transport by any trivialization and absorb boundary isotopy in a collar, using the kernel argument above. The undecorated link after mutation is thus equivalent to the undecorated link before it. Restoring the two retained pieces ties their one-arc closures, with all their closed components, into the two indicated strand intervals. The extension can interchange or reverse those intervals.

More explicitly, this restoration forms connected sums of the undecorated link and the two closures, taken along the corresponding components. A split factor would leave a split part after the sums, since summing intervals can be chosen small and off a splitting sphere. Primeness leaves at most one non-unknot factor, by the two-point spheres exhibiting the sums and the primeness of the unknot. If the undecorated link is that factor, both pieces are trivial arcs. If a retained closure is that factor, the undecorated link is one unknot, so moving the attachment along it or reversing the attaching interval leaves the same unoriented closure. This also covers the all-trivial case. Thus no essentiality assumption on all seams is needed.

\needspace{4\baselineskip}\subsection{Hidden sphere in the alternating diagram}

Cap meridians at the link and carry each puncture with the isotopy. Here \(P\) denotes a puncture and \(S\) a saddle passage. In the hidden standard form the two upper loops each use both saddle bubbles, by the no-repeat condition of Lemma 1(ii). Each saddle supplies two upper arcs. Four upper passages therefore give two saddle disks, and they cannot both be in one bubble. Remove those two footprint disks from the projection sphere, flattening the other bubble boundaries for this description. Outside the two disks the common traces of the upper and lower loops are four disjoint spanning arcs of the resulting annulus, each containing exactly one \(P\). There is no extra loop. Each end circle has one strand germ between each pair of adjacent arc ends.

At an upper hemisphere the two saddle arcs avoid the overpass, which divides that hemisphere into two halves. They pair the ends flanking each of the two underpass germs. The lower pairing flanks the overpass germs. The upper matchings at the two ends of the annulus agree under transport along the four arcs, since otherwise their union along the arcs is one cycle instead of two \(\mathrm{PSPS}\) cycles. Consequently a sector with an overpass germ at one pole has an overpass germ at the other, and likewise for underpasses.

Number the four sectors cyclically 1, 2, 3, 4, with 1 and 3 the overpass sectors. In each sector there are just four entrances, the two pole germs and the punctures on its two sides. Take a disk containing all the interior diagram except four small end segments, including any closed components. The four labeled punctures are \(a\) on 12, \(b\) on 23, \(c\) on 34 and \(d\) on 41. A common homeomorphism of the projection sphere sends the poles to \copyformula{00B1007A}{\pm z}, sector disks to small identical round disks at \(+x\), \(+y\), \copyformula{22120078}{-x}, \copyformula{22120079}{-y} respectively and \(a,b,c,d\) to the successive equatorial midpoints. Map each strip with its two marked sides and its four short entrances, then fill the pole disks. This transports the whole diagram with any winding of the four arcs around the annulus. Concretely cut the annulus along one arc and straighten the remaining parallel arcs in the resulting rectangle. Match the four boundary intervals in each sector before moving its inner disk. No isotopy fixing the inserts or choice of boundary framing is presumed.

The incidence is the octahedron with opposite pole vertices kept as crossings and the four equatorial vertices expanded to disks. More explicitly, in the notation of Hass--Thompson--Tsvietkova Fig. 2 the two 13 strands are the overpassing connectors and the two 24 strands are underpassing. The four remaining joins \copyformula{006520812082}{e_{12}}, \copyformula{006520822083}{e_{23}}, \copyformula{006520832084}{e_{34}}, \copyformula{006520812084}{e_{14}} contain a, \(b\), \(c\), \(d\) respectively. Take \(z\) positive at the first crossing and negative at the second, choosing the cyclic direction consistently. All labels are transported with the diagram, including through any initial isotopy.

\needspace{4\baselineskip}\subsection{Concrete surface}

Use the unit sphere with coordinates \((x,y,z)\) as projection, with normal coordinate \(t\) in a product collar. Take the exterior diagram on the three coordinate great circles. At the two \(z\) poles the \(xz\) circle crosses over the \(yz\) circle. Put the equatorial joins at \(t = 0\), use small symmetric crossing bubbles at \copyformula{00B1007A}{\pm z}, and leave only the four disk interiors unspecified. A representative of the splitting sphere is the graph \copyformula{00740020003D002003B50028007900B2002022120020007800B20029}{t = \varepsilon (y^2 - x^2)}, with \copyformula{03B5}{\varepsilon } positive and small. Keep the insert heights, including all their crossing bubbles, smaller in absolute value than the minimum of \copyformula{007C03B50028007900B2002022120020007800B20029007C}{|\varepsilon (y^2 - x^2)|} on their corresponding disks.

More explicitly, the disks at \copyformula{00B10078}{\pm x} and \copyformula{00B10079}{\pm y} have their four ports on the incident great-circle edges. All unmodified edges run at height zero except in the pole bubbles. At either pole take the bubble \copyformula{007800B20020002B0020007900B20020002B0020007400B2002022640020007200B2}{x^2 + y^2 + t^2 \leq  r^2} in the local coordinates \(x,y,t\), with \(r\) small. Use the upper semicircle at \(y = 0\) and the lower one at \(x = 0\). The collar can be scaled so that the graph and all bubbles lie inside it.

The graph meets the equator strands just at \(a,b,c,d\). It separates the \(xz\) overpass from the \(yz\) underpass at each pole. Its zero trace off the polar disks is the four diagonals \copyformula{00780020003D002000B10079}{x = \pm y}. In a round polar bubble with coordinates \((x,y,t)\) the graph cuts out a saddle disk. Its upper boundary arcs flank the \(y\) germs, its lower arcs flank the \(x\) germs. The two positive sectors give the two upper caps, the negative ones the lower caps. Inside the \(x\) disks the whole tangle lies above the graph and inside the \(y\) disks it lies below.

Indeed the curve on each polar bubble obeys \copyformula{007800B20020002B0020007900B20020002B002003B500B20028007900B2002022120020007800B2002900B20020003D0020007200B2}{x^2 + y^2 + \varepsilon ^2(y^2 - x^2)^2 = r^2}. Along each projected ray the left side increases strictly from zero, giving one boundary point. The four changes of sign are the four prescribed diagonal ends. The caps outside the two pole disks are the graph over the four sectors trimmed by these boundary arcs, since the other bubbles lie entirely on the prescribed side.

\needspace{3\baselineskip}\noindent \textbf{Identification of the sphere.} Match the four trace arcs and each \(P\) as above. On each hemisphere the matching arcs on the respective sides of the pass can be aligned relative to the pass and the four ends. The disks inside each active bubble are then unique up to isotopy relative to the boundary. Outside the bubbles, cap systems with those boundary circles in the two balls are unique as well. Indeed disjoint proper disk systems with the same boundary in a ball are equivalent rel boundary by cutting into balls, extending the matching boundary maps over each ball and using the Alexander trick. The interiors of these balls before cutting contain no link. Thus these choices introduce no braid at the marks. Pairwise parallelism also carries the marks by its four product strands. The subsequent marked class must still be transported by conjugation.

\needspace{4\baselineskip}\subsection{The three marked regluings}

Write \(U\) for the ball above the graph and \(V\) for the ball below it. Use the same projection coordinates on their common boundary \(F\). Write \(X\), \(Y\), \(Z\) for the restrictions to \(F\) of the respective half-turns of the projection sphere about the \(x\), \(y\), \(z\) axes. Extend each in the collar by keeping \(t\) unchanged and over the two end balls by coning. The graph function is invariant, so each map preserves each ball. These are symmetries of the framework outside the four insert disks. No symmetry of an insert is required.

Label the original marks by their transported names. In order \(a,b,c,d\) their \((x,y)\) signs are \copyformula{0028002B002B0029002C002000282212002B0029002C00200028221222120029002C00200028002B22120029}{({+}{+}),\,({-}{+}),\,({-}{-}),\,({+}{-})}, all at \(z = t = 0\). \(X\) sends that ordered list of marks to \(d,c,b,a\). \(Y\) sends it to \(b,a,d,c\). \(Z\) sends it to \(c,d,a,b\). As actual maps of \(F\), \(X\) and \(Y\) commute and \copyformula{0059207B00B900580020003D0020005A}{Y^{-1}X = Z}. Their fixed points are the two points of the graph over the corresponding axis, off the marks.

\needspace{3\baselineskip}\noindent \textbf{Gluing convention.} In the cut pair identify \(p\) on \(U\) to \(g(p)\) on \(V\). To draw this in the original ambient sphere, map the \(U\) tangle by \(A\) and the \(V\) tangle by \(B\) and then use the original identity seam. This works exactly when \(A(p) = B(g(p))\) on \(F\). The effective map is \copyformula{00670020003D00200042207B00B90041}{g = B^{-1}A}. Each row below gives images of the original \(a,b,c,d\) on each side in the common picture, then the original \(V\) partners of the ordered \(U\) marks.

\needspace{3\baselineskip}\noindent \textbf{\(X = (a\,d)(b\,c)\).} Use \(A = X\), \(B = 1\). \(U\) images \(d,c,b,a\) and \(V\) images \(a,b,c,d\) give partners \(d,c,b,a\). This rotates the inserts at \(+x\) and \copyformula{22120078}{-x}, slots 1 and 3.

\needspace{3\baselineskip}\noindent \textbf{\(Y = (a\,b)(c\,d)\).} Use \(A = 1\), \(B = Y\). \(U\) images \(a,b,c,d\) and \(V\) images \(b,a,d,c\) give partners \(b,a,d,c\). This rotates the inserts at \(+y\) and \copyformula{22120079}{-y}, slots 2 and 4.

\needspace{3\baselineskip}\noindent \textbf{\(Z = (a\,c)(b\,d)\).} Use \(A = X\), \(B = Y\). After the \(U\) move the images are \(d,c,b,a\) against \(a,b,c,d\). After the \(V\) move they are \(d,c,b,a\) against \(b,a,d,c\). Matching equal positions gives partners \(c,d,a,b\). This rotates all four inserts. Both moves use the same cut boundary. Equivalently one can take \(A = Z\), \(B = 1\), transporting slots 1 and 3 into one another.

\needspace{4\baselineskip}\subsection{What is drawn after gluing}

The part of the exterior framework in \(U\) consists of the two \(xz\) connectors with the overpasses at the poles and the half-joins from the \(x\) slots to the four marks. \(X\) interchanges the poles, takes each \(x\) slot to itself and interchanges its two equatorial half-joins. It sends that part of the framework exactly onto itself. Likewise \(Y\) preserves the \(yz\) connectors with the two underpasses and the half-joins on the \(y\) side. Thus the assembled link is already in the same exterior projection with the same overpasses and underpasses. There are no added crossings at the marks.

For the listed choices using \(X\) on \(U\) or \(Y\) on \(V\), at every moved slot the north and south ports interchange. The equatorial ports also interchange, \(d\) with \(a\) at 1, \(a\) with \(b\) at 2, \(b\) with \(c\) at 3, and \(c\) with \(d\) at 4. These are actual half-turns of the round insert disks, keeping normal height. If performed as individual visible disk rotations, their supports miss \(a,b,c,d\). The changes of boundary partners above come from the identifications of the cut balls. No intermediate relabeling of the marks is used.

\needspace{3\baselineskip}\noindent \textbf{Alternation.} Orient the projection sphere and checkerboard color the connected alternating diagram. At an outward germ of a crossing, the color immediately to its left determines over or under by one rule throughout. Indeed colors and types both alternate around the crossing, and along an edge the two outward directions are opposite and the two types opposite. Connectedness propagates the rule. Each slot boundary has four successive intervals of alternating colors. Its half-turn matches each interval to the opposite one, of the same color. The transported coloring therefore joins the old exterior coloring, and every crossing still satisfies the very same rule because each turn preserves both projection orientation and height. Following any edge now gives opposite types at its ends, proving alternation.

This check needs no first crossing on an insert strand. It works for straight-through strands without crossings, either traversal, and components closed by the new connections. Every closed component inside a ball or a slot is carried in its entirety, with all its crossings. A component without any crossings satisfies alternation vacuously. No components are deleted and no orientation assignment is required.

\needspace{4\baselineskip}\subsection{Visible case and use}

For completeness the same coloring test covers a visible circle. Put its marks at square corners. A normal half-turn is the disk rotation above. A turn about either in-plane axis through opposite side midpoints reflects the disk and reverses heights. It preserves the boundary interval colors. Reversal of left and right and interchange of over and under compensate, giving the same crossing rule. These are the three classes by the lift test. See also the discussion of disc mutation in \href{https://math.mcmaster.ca/~boden/preprints/hub51.pdf\#page=7}{Boden--Dancso--Lin--Wilkinson-Finch, Fig. 5}~\cite{BDLW}.

After each actual Conway regluing, the unmarked double cover stays homeomorphic, since the boundary map lifts, up to deck choice and isotopy, to a torus translation. In the application the common cover is nontrivial and irreducible. By the reduction in \S{}1 each successive branch is prime and nonsplit. Reduce its new alternating projection and carry the next specified sphere and its marks along. Only the actual regluings in the proposed cover argument require this induction. The local disk rotations above merely describe one reglued link.

\needspace{3\baselineskip}\noindent \textbf{Move count.} The construction uses two visible insert turns for \(X\), two for \(Y\) and four for their product. The marked identifications show that these turns realize the required regluings in the normal form. It does not verify the stronger count of two in every case reported by Garoufalidis--Norin--Vuong, or assert that four are necessary. It makes no use of an alternating diagram for the mutant before constructing one.

\needspace{4\baselineskip}\subsection{Research and writing}

Joshua Wicoff directed this project. OpenAI's GPT-6.3 Astra in ChatGPT generated the proposed proof, including the arguments in the appendix. ChatGPT and Codex were used for the literature search, drafting, revision and independent AI checks of the arguments and sources. These were internal checks. No human referee verdict or formal verification is claimed.

\needspace{9\baselineskip}


\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt plus 1pt}
\setlength{\parskip}{0pt}

\bibitem{K3} R. \.{I}. Baykur, R. C. Kirby and D. Ruberman (eds.). \href{https://bpb-us-e2.wpmucdn.com/websites.umass.edu/dist/b/22144/files/2026/04/K3-problem-list-watermarked.pdf}{\emph{K3 -- A New Problem List in Low-Dimensional Topology}}. Preliminary version (2026), p. 26, Problem 1.17, scribed by J. Greene.

\bibitem{BDLW} H. U. Boden, Z. Dancso, D. J. Lin and T. S. Wilkinson-Finch. \href{https://math.mcmaster.ca/~boden/preprints/hub51.pdf}{\emph{Mutation, surface graphs, and alternating links in surfaces}}. Preprint, Fig. 5.

\bibitem{BKN} M. Boileau, T. Kitano and Y. Nozaki. \href{https://arxiv.org/pdf/2510.12372}{\emph{A preorder on the set of links with applications to symmetric unions}}. \mbox{arXiv}:2510.12372, Lemma 3.1.

\bibitem{BP} M. Boileau and J. Porti. \href{https://www.numdam.org/item/AST_2001__272__179_0.pdf}{\emph{Thurston's hyperbolic Dehn filling theorem}}. Appendix B, Astérisque 272 (2001), 179--196.

\bibitem{BW} M. Boileau and R. Weidmann. \href{https://msp.org/gtm/2008/14/gtm-2008-14-007p.pdf}{\emph{On invertible generating pairs of fundamental groups of graph manifolds}}. Geometry \& Topology Monographs 14 (2008), 105--128.

\bibitem{BGH1} S. Boyer, C. McA. Gordon and Y. Hu. \href{https://arxiv.org/html/2106.14378v5}{\emph{Slope detection and toroidal 3-manifolds}}. \mbox{arXiv}:2106.14378v5, Theorem 2.13.

\bibitem{BGH2} S. Boyer, C. McA. Gordon and Y. Hu. \href{https://arxiv.org/html/2402.15914v1}{\emph{Cyclic branched covers of Seifert links and properties related to the ADE link conjecture}}. \mbox{arXiv}:2402.15914v1, Theorem 1.1 and Proposition 2.1.

\bibitem{Boy} K. Boyle. \href{https://arxiv.org/pdf/2002.08191}{\emph{Involutions of alternating links}}. \mbox{arXiv}:2002.08191v2, Definitions 3.5--3.6 and Theorem 4.6.

\bibitem{CM} R. D. Canary and D. McCullough. \href{https://math.ou.edu/~dmccullough/research/pdffiles/cm.pdf}{\emph{Homotopy Equivalences of 3-Manifolds and Deformation Theory of Kleinian Groups}}. Theorem 2.8.1 and Lemma 2.8.5.

\bibitem{CKP} A. Champanerkar, I. Kofman and J. S. Purcell. \href{https://arxiv.org/pdf/1910.13131}{\emph{Right-angled polyhedra and alternating links}}. \mbox{arXiv}:1910.13131, \S{}3.

\bibitem{DL} J. Dinkelbach and B. Leeb. \href{https://msp.org/gt/2009/13-2/gt-v13-n2-p15-s.pdf}{\emph{Equivariant Ricci flow with surgery and applications to finite group actions on geometric 3-manifolds}}. Geometry \& Topology 13 (2009), 1129--1173.

\bibitem{FM} B. Farb and D. Margalit. \emph{A Primer on Mapping Class Groups}. Princeton University Press, 2012, \S{}2.2, pp. 55--57.

\bibitem{Fon} B. Fontaine. \href{https://pi.math.cornell.edu/~bfontain/partiii.pdf}{\emph{Alternating Knots}}. Part III essay, Definitions 2.7--2.9 and Theorem 2.10.

\bibitem{GNV} S. Garoufalidis, S. Norin and T. Vuong. \href{https://people.mpim-bonn.mpg.de/stavros/publications/printed/flag_algebras_and_the_stable_coefficients_of_the_jones_polynomial.pdf}{\emph{Flag algebras and the stable coefficients of the Jones polynomial}}. European Journal of Combinatorics 51 (2016), 165--189.

\bibitem{Gr1} J. E. Greene. \href{https://etnyre.math.gatech.edu/TechTopology/2011/GreeneQuestions.pdf}{\emph{Conway mutation and alternating links}}. Tech Topology Conference follow-up questions, December 2011, Conjecture 0.3.

\bibitem{Gr2} J. E. Greene. \href{https://arxiv.org/pdf/1103.0487}{\emph{Lattices, graphs, and Conway mutation}}. Inventiones Mathematicae 192 (2013), 717--750. Published Conjecture 1.4, numbered 1.3 in \mbox{arXiv}:1103.0487.

\bibitem{HTT} J. Hass, A. Thompson and A. Tsvietkova. \href{https://arxiv.org/pdf/1906.06571}{\emph{Tangle decompositions of alternating link complements}}. \mbox{arXiv}:1906.06571, Lemma 2.1 and Proposition 3.2.

\bibitem{Hat} A. Hatcher. \href{https://pi.math.cornell.edu/~hatcher/3M/3Mfds.pdf}{\emph{Notes on Basic 3-Manifold Topology}}. Chapter 1, canonical decomposition.

\bibitem{JWW} B. Jiang, S. Wang and Y.-Q. Wu. \href{https://arxiv.org/pdf/math/9610220}{\emph{Homeomorphisms of 3-manifolds and the realization of Nielsen number}}. \mbox{arXiv}:math/9610220, Corollaries 3.12 and 4.6.

\bibitem{KP} AlecKriebel/Math. \href{https://github.com/AlecKriebel/Math/pull/251}{\emph{KP-1.17: mixed alternation and common double-branched covers}}. Problem 2676, partial results, GitHub draft pull request 251, 1 October 2026.

\bibitem{Kup} G. Kuperberg. \href{https://msp.org/pjm/2019/301-1/pjm-v301-n1-p10-p.pdf}{\emph{Algorithmic homeomorphism of 3-manifolds as a corollary of geometrization}}. Pacific Journal of Mathematics 301 (2019), 189--241, Theorem 6.3.

\bibitem{Liu} Y. Liu. \href{https://msp.org/agt/2012/12-3/agt-v12-n3-p03-p.pdf}{\emph{A J\o{}rgensen--Thurston theorem for homomorphisms}}. Algebraic \& Geometric Topology 12 (2012), 1301--1311.

\bibitem{MR} M. Mecchia and M. Reni. \href{https://msp.org/pjm/2002/202-2/pjm-v202-n2-p10-s.pdf}{\emph{Hyperbolic 2-fold branched coverings of links and their quotients}}. Pacific Journal of Mathematics 202 (2002), 429--447.

\bibitem{MSch} M. Mecchia and B. Schilling. \href{https://rendiconti.dmi.units.it/volumi/57/017.pdf}{\emph{Involutions of spherical 3-manifolds}}. Rend. Istit. Mat. Univ. Trieste 57 (2025), article 17.

\bibitem{MS} W. H. Meeks III and P. Scott. \href{https://doi.org/10.1007/BF01389073}{\emph{Finite group actions on 3-manifolds}}. Inventiones Mathematicae 86 (1986), 287--346.

\bibitem{Men} W. Menasco. \href{https://doi.org/10.1016/0040-9383(84)90023-5}{\emph{Closed incompressible surfaces in alternating knot and link complements}}. Topology 23 (1984), 37--44.

\bibitem{MT} W. Menasco and M. Thistlethwaite. \href{https://annals.math.princeton.edu/1993/138-1/p03}{\emph{The classification of alternating links}}. Annals of Mathematics 138 (1993), 113--171.

\bibitem{OS} P. Ozsváth and Z. Szabó. \href{https://arxiv.org/pdf/math/0309170}{\emph{On the Heegaard Floer homology of branched double-covers}}. \mbox{arXiv}:math/0309170, \S{}3.

\bibitem{PP} C. Petronio and J. Porti. \href{https://arxiv.org/pdf/math/9901045}{\emph{Negatively oriented ideal triangulations and a proof of Thurston's hyperbolic Dehn filling theorem}}. \mbox{arXiv}:math/9901045, Theorem 0.1.

\bibitem{Sou} J. Souto. \href{https://www.numdam.org/item/AFST_2010_6_19_3-4_589_0.pdf}{\emph{A remark on the action of the mapping class group on the unit tangent bundle}}. Annales de la Faculté des Sciences de Toulouse 19 (2010), 589--601.

\bibitem{Thi} M. Thistlethwaite. \href{https://msp.org/pjm/1991/151-2/pjm-v151-n2-p09-s.pdf}{\emph{On the algebraic part of an alternating link}}. Pacific Journal of Mathematics 151 (1991), 317--333, Definition 2.4 and Fig. 3.

\end{thebibliography}
\end{document}